\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\title[Wilson coordinates and four frames]{Wilson coordinates, enhanced roots and four elliptic frames of trinomial K3 partners}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\begin{document}
\raggedbottom
\begin{abstract}
We give a marked inverse period dictionary from the trinomial
coordinates of a six-line double plane to a two-Wilson-line
Narain chart of its K3 partner. An index-two even sublattice is
essential. Four primitive gauge embeddings give explicit representatives.
Rational period lines give constant torsion holonomies
in each frame. A short-vector test in the dual moving lattice
recovers all extra roots and the Mordell--Weil height forms of four
elliptic frames. We give the parameters of the seven trinomial
curves and work out their fibre configurations. At the point N16
the four frames have the same height lattice of determinant six.
A symmetric-square construction glues the period data on a congruence cover and detects a global cusp obstruction. The identifications of the marked curves use the
period calibration of the companion studies.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
A product of three trinomial generating functions leads to a K3
surface $S$, a six-line double plane $Y$ and a partner $X$.
The last surface carries the lattice polarization
\[
 M=H\oplus E_7(-1)^2,\qquad
 L=M^\perp=H^2\oplus\langle-2,-2\rangle ,
\]
where $H$ is the integral hyperbolic plane and $M^\perp$ is taken
in the K3 lattice. Powers of lattices denote orthogonal sums.
The construction of the partner and the duality framework are due
to Clingher, Malmendier and Shaska \cite{CMS}. Clingher, Hill and
Malmendier \cite{CHM} give the four generic elliptic frames and their
physical interpretations. Our question is how the \emph{marked}
periods on $S$ enter these descriptions and how the four frames
specialize along explicit curves.

The lattice of a very general double plane is
$H(2)^2\oplus\langle-2,-2\rangle$ on the transcendental side.
In particular $T(Y)$ is not $T(X)(2)$, as emphasized already in
\cite[Remark 4.8]{CMS}. Passing directly from rational periods
to an integral heterotic basis would overlook this distinction.

\begin{introtheorem}[Marked dictionary]\label{a}
In the marking specified in Section~\ref{cal}, put
$t_i=\log(q_i)/(2\pi i)$, $t_v=\log(q_v)/(2\pi i)$ and
$t_0=2t_v+\sum_{i=1}^3t_i$. A Narain representative for the
standard frame of the partner and, with the gauge embeddings of
Section~\ref{split}, for all four frames is
\begin{equation}\label{dict}
 U=t_0-t_1-1,\quad T=t_0-t_2-1,\quad
 Z_1=\tfrac12-t_v,\quad Z_2=\tfrac12-t_v-t_3 .
\end{equation}
On every rational affine ray $t=a+b\tau$ in the positive cone
the two real holonomy vectors in this representative are rational
and constant. Conversely, in this chart constant rational holonomies
and a bare K\"ahler parameter rational affine in $U$ give such a ray.
\end{introtheorem}

\begin{introtheorem}[Four frames]\label{b}
For any marked $M$-polarized K3 surface with one of the four
persistent fibre and section pairs, the algebraic vectors in $L^\vee$
of negative square $-2,-1,-1/2$ suffice to determine all new
root directions. Their use depends on the frame as in
Section~\ref{enhance}. Orthogonal projection of the algebraic
part of $L^\vee$ gives the section height lattice.
At N16 the standard, alternate, base-fibre-dual and maximal
root systems are respectively
\[
 E_7^2+A_2,\qquad D_{12}+2A_1+A_2,\qquad
 E_8+D_6+A_2,\qquad D_{14}+A_2 .
\]
The free Mordell--Weil groups have the common height matrix
$\left(\begin{smallmatrix}3&-1\\-1&7/3\end{smallmatrix}\right)$
in suitable bases.
\end{introtheorem}

Here and below a root system uses the positive ADE name for
a negative-definite configuration. Our assertions concern complex
geometric sections. The root and height rule applies independently
of the trinomial marking. The specific transcendental and height data
for N16 use that marking. We do not classify all elliptic pencils
on a Picard-rank-twenty K3.

\section{Strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[ext] (s) at (0,0) {Trinomial marking\\\cite{Periods,Integral}};
\node[ext] (k) at (4.9,0) {Six-line partner\\\cite{CMS}};
\node[ext] (f) at (9.8,0) {Four frames\\\cite{CHM}};
\node[main] (y) at (0,-1.9) {Double-plane lattice\\and even part};
\node[main] (q) at (4.9,-1.9) {Dual lattice\\and gluing};
\node[base] (m) at (9.8,-1.9) {Birational charts\\and fibres};
\node[main] (w) at (0,-3.8) {Wilson coordinates\\and rational rays};
\node[main] (z) at (4.9,-3.8) {Roots and\\height pairings};
\node[main] (n) at (9.8,-3.8) {Seven curves\\and N16};
\foreach \i/\j in {s/y,k/y,k/q,f/m,f/q,y/w,q/z,w/z,z/n,m/n}
 \draw[arr] (\i)--(\j);
\end{tikzpicture}
\end{center}
Dashed nodes mark inputs. The integral comparison is given below,
including the index-two passage. The fibre calculation is independent
of that comparison and tests the root enhancement at N16.
The physical interpretation follows the eight-dimensional dictionary
of \cite{CMS,CHM}. It does not prove a string duality.

\section{Two changes of integral structure}\label{cal}
Write
\[
 S:\quad z\prod_i(r_i+b_i+c_i/r_i)=1 ,
 \qquad Y=S/\{\text{even inversions }r_i\mapsto c_i/r_i\}
\]
with smooth minimal models understood. The map $\phi:S\dashrightarrow
Y$ has degree four. Indeed the three quadratic extensions of
the product torus, one for each pair $b_i\pm2\sqrt{c_i}$,
have independent square classes by their separate branch valuations.
The product character gives the double plane in Section~\ref{frames}.
For the full chart the six slopes are nonzero and distinct within
each pair, with no transversal product one after absorbing $z$.
The two inversions in a generator preserve the residue two-form.

\paragraph{Period input.}
In the chart $b_i\ne0$ take $u_i=c_i/b_i^2$, $v=z\prod b_i$.
Use the holomorphic period
$f=\sum_{n\ge0}v^n\prod_i [x^n](x^2+x+u_i)^n$ and the logarithmic
period ratios normalized at the positive cusp by
$q_i/u_i,q_v/v\to1$. More precisely choose the Frobenius solutions
with leading terms $f\log u_i,f\log v$ and holomorphic remainders
of zero constant term, divide by $f$ and exponentiate
\cite[\S7]{Periods}. Put $[T,T']=T_0T'_0-\sum_{i=1}^3 T_iT'_i$
and $D(T)=[T,T]$. In this section $T$ inside a triple is a
four-vector, distinct from the scalar in \eqref{dict}.

Our inputs from \cite[Theorem 6.1 and proof]{Integral} are the
following. The marked period line is generated by $n(t)=(1,t,D(t))$,
the rational intersection form on the moving part is
\[
 B((X,T,W),(X',T',W'))=2[T,T']-XW'-X'W ,
\]
and its integral lattice for $S$ is
$\Lambda_S=\Z\oplus P\oplus\Z$ where
$P=\{T\in\Z^4:\sum T_j\equiv0\bmod2\}$.
Cusp translations and a simple nodal loop act by
\[
 N_b:(X,T,W)\mapsto (X,T+bX,W+2[b,T]+D(b)X),\quad b\in P ,
 \qquad R_\delta,\quad\delta=(1,0,1)
\]
respectively, with $R_\delta$ reflection in $\delta$.
The translations are generated by the three $e_0+e_i$ and $2e_0$.
The node corresponds to
$v\prod_i(1+2\sqrt{u_i})=1$ with real $0<u_i<1/4$.
In the covering calculation $\delta$ is determined up to sign by
its vanishing sphere with normalized period $\pm f(1+D(t))$.
In logarithmic torus coordinates the maximum is a nondegenerate critical point, since each one-variable second derivative is nonzero and mixed terms vanish there. The other critical products are smaller. The derivative in $v$ is nonzero, so the smoothing parameter has order one. Picard--Lefschetz gives the reflection on the original base before the simultaneous resolution. The marked statements use these inputs explicitly.

\begin{proposition}\label{latt}
For the very general moving spaces, identify $T(Y)$ rationally
by $\phi^*/2$. Then
\[
 \Lambda_Y=\{(X,T,W)\in\Z^6:X\equiv W\bmod2\}.
\]
The degree-two arrow $\psi:Y\dashrightarrow X$ of the alternate
pencil identifies $T(X)$, with its original form, with
\[
 \Lambda_X=\{(X,T,W)\in\Lambda_Y:\textstyle\sum T_i\equiv X\bmod2\},
 \qquad B/2 .
\]
\end{proposition}
\begin{proof}
Pullback on transcendental cohomology multiplies the form by
the degree, by resolving the graph and discarding exceptional
divisors. The ranks are six by the period input and
\cite[Proposition 3.2, Remark 4.8]{CMS}. The integral image
$\Lambda$ of $T(Y)$ by $\phi^*/2$ is twice an odd unimodular
form as an abstract lattice. The translations and $R_\delta$
preserve it. In fact the quotient and map exist on the same
base as $S$ without ordering the two roots in each pair.
The nodal loop is taken on the smooth locus around the critical
value, and permutations of branch nodes merely permute their
exceptional configurations. The graph acts on the moving local
systems there. Equivalently resolve the double plane along the
finite \'etale family of pairwise crossings before transport.

The primitive vector of $\Lambda$ on the reflecting line is
$k\delta$ with $k>0$ rational. Its square is $-2k^2$ so
$k^2$ is integral and $k$ is integral. Its divisibility is two,
since $\Lambda$ is twice unimodular. Reflection invariance then
forces $2/k^2$ integral. Thus $k=1$. The translation orbit includes
$(1,b,1+D(b))$ for every $b\in P$. Second differences for
$b=e_0+e_1,e_0+e_2$ yield $2e_W$. Subtraction now gives every
$(0,b,0)$ since $D(b)$ is even.

Pairing with $2e_W$ and $\delta$ gives $X,W$ integral of the same
parity. Pairing with the middle $P$ forces all four $T_i$ integral
or all half-odd-integral. In the latter case $D(T)$ has fractional
part $1/2$, contrary to evenness. This proves
$\Lambda\subseteq\Lambda_Y$, and equality follows since both
absolute determinants are $64$. Finally $\psi^*T(X)$ has index
two in $T(Y)$ by the determinant formula $2^6\cdot4/64=4$
for the square of the index. It lies in the even part for $B/2$.
This even part has index two, since $B/2$ is odd unimodular.
The norm $D(T)-XW$ gives precisely the second parity test.
\end{proof}

\paragraph{Specialization and choice of marking.}
The coordinates apply by transport on a regular branch. For precision
we explain how to use the very general comparison at a regular
special point. Suppose the models and pencils used there admit
the ADE simultaneous resolutions described in
Section~\ref{frames}. Choose a disk through the point with a very
general second point and pass to a finite base change achieving
these resolutions. On the very general locus the six-line
identification and isogeny give an integral isometry from the
lattice $\Lambda_X$ with form $B/2$ to the moving lattice of the
partner, matching the period lines. There are only countably many
integral maps between two marked lattices. For each the condition
of equality of period lines is analytic. An uncountable set of
such equalities on the disk forces one map to give equality
throughout. The same argument applied to tuples of maps keeps the
markings of the four pencils compatible with a single generic
$M$ and the same $L$. Indeed on very general members they are
the four pencils of a single surface by the birational maps below.
The generic fibre and section classes remain the distinguished
classes on specializing the resolved pencils. The section avoids
the Weierstrass singularities and the fibre class is pulled back
from the fixed base. Consequently we can calculate in one marked
K3 lattice with four specified hyperbolic planes. The actual
transcendental lattice is the intersection with the smallest
rational subspace containing the period, by the Lefschetz theorem
on $(1,1)$ classes. This gives a compatible choice of marking,
without choosing a preferred isometry of singular models. We use the section and fibre pair separately on each resolved pencil. The period argument gives Hodge isometries. It does not assert simultaneous preservation of the four special K\"ahler chambers by a prescribed limiting graph. For unpolarized specialization see also \cite[Specialization]{VII}.

\section{Tube coordinates and torus data}\label{tube}
Use $B/2$ on $\Lambda_X$. The following integral elements give
an adapted basis.
\[
 \begin{split}
 e&=(0,0,-2),\quad f=(1,e_0,1),\qquad
 h(v)=(0,v,2v_0),\\
 e'&=h(1,1,0,0),\quad f'=h(1,0,1,0),\quad
 m_{1,2}=h(1,1,1,\pm1).
 \end{split}
\]
Here $h$ of four entries means $h$ of the resulting vector.
The two hyperbolic pairs have pairing one and the last two
vectors are orthogonal of norm $-2$. The determinant in the
original six coordinates has absolute value four, the index of
$\Lambda_X$ in $\Z^6$. Writing the period as
\begin{equation}\label{narain}
 \Omega=f+(Z\cdot Z-TU)e+Te'+Uf'+Z_1m_1+Z_2m_2
\end{equation}
and comparing the four middle coordinates gives \eqref{dict}.
Here the dot denotes the bilinear sum of products, without
conjugation. One has
\[
 (\Omega,\bar\Omega)=
 4(\operatorname{Im}U\,\operatorname{Im}T-
       |\operatorname{Im}Z|^2).
\]
Take the component $\operatorname{Im}U>0$, which contains
the indicated cusp. Equivalently the matrix with diagonal $U,T$
and off-diagonals $Z_1+i Z_2,Z_1-i Z_2$ has positive Hermitian
imaginary part. This is the tube domain of \cite[(2.23)]{CHM}.

\paragraph{From the chart to a representative.}
In the standard frame take a root of squared length two in each
positive $E_8$ as the direction for the Wilson parameters.
Its orthogonal root system is $E_7$. Gluing the two $E_7(-1)$
blocks to the $m_i$ directions thus embeds the chart in the even
unimodular Narain lattice $H^2\oplus E_8(-1)^2$. This choice is
available for the standard frame since the discriminant identifications
can only interchange the two classes of the individual blocks,
and their interchange lifts to a permutation of the blocks.
We use the conventions of \cite[(4)--(6)]{NR}, with two
orthogonal directions and $\alpha'=1$. Let $a,b\in\mathbb R^2$
be the components of the Wilson lines on the first and second
cycles along these roots. Write $T_{\rm b}$ for the bare K\"ahler
coordinate. The standard parametrization and its inverse are
\begin{align}
 Z&=Ua-b,\qquad T=T_{\rm b}+a\cdot Z, \label{hol}\\
 a&=\frac{\operatorname{Im}Z}{\operatorname{Im}U},\qquad
 b=\operatorname{Re}U\,a-\operatorname{Re}Z,\qquad
 T_{\rm b}=T-a\cdot Z . \label{inv}
\end{align}
The two single-root shifts add since the roots are orthogonal
and the shift is half their lattice pairing. The positivity
inequality gives the area $\mathcal A=\operatorname{Im}T_{\rm b}>0$.
The real two-form parameter is $B_{12}=\operatorname{Re}T_{\rm b}$,
and the dimensionless metric is
\[
 G=\frac{\mathcal A}{\operatorname{Im}U}
   \begin{pmatrix}1&\operatorname{Re}U\\
          \operatorname{Re}U&|U|^2\end{pmatrix}.
\]
Indeed $\sqrt{\det G}=\mathcal A$ and
$(G_{12}+i\sqrt{\det G})/G_{11}=U$.

\paragraph{Direct check of the Narain plane.}
Let $n,m$ denote winding and momentum, $g$ the Euclidean gauge vector,
$\eta[n,m,g]=2n^tm+g^tg$, and put
\[
 A=(\textstyle\sum_i a_i\alpha_i,\ \sum_i b_i\alpha_i),\qquad
 C=B+\tfrac12 A^t A,\qquad \alpha_i\cdot\alpha_j=2\delta_{ij},
\]
where $B$ here is the antisymmetric two-form. Completing the squares
in the generalized metric $\mathcal H$ of \cite[(4)]{NR} gives
\[
 (\mathcal H+\eta)[n,m,g]
 =\|m-Cn-A^tg+Gn\|^2_{G^{-1}}+2\|g+An\|^2 .
\]
Indeed the cross term from the first square is
$2n^t(m-Cn-A^tg)$ and $2n^t Cn=\|An\|^2$. This recovers the sum
of the metric and the displayed lattice form. The kernel therefore has
$g=-An$ and $m=(B-\tfrac12A^t A-G)n$. On it the form $-\eta$
is $2n^tGn$, positive definite. Complexify and use $n=(-U,1)^t$.
The metric formula gives $(B-G)n=T_{\rm b}(1,U)^t$. Thus
\[
 g=\sum_i Z_i\alpha_i,\qquad
 m=(T_{\rm b}+a\cdot Z,UT_{\rm b}+b\cdot Z)^t
   =(T,UT-Z\cdot Z)^t.
\]
The unit directions for $(n_1,n_2,m_1,m_2)$ map respectively to
$(-f',f,e',-e)$ for the reversed form. This gives exactly
\eqref{narain}, simultaneously verifying both shifts. The calculation
uses only the Gram matrix of the two gauge roots.

On a rational affine line every entry in \eqref{dict} has
rational constant and slope in $\tau$, with the slope of $U$
nonzero by positivity. Equations \eqref{inv} therefore yield
constant rational $a,b$ and
\begin{equation}\label{rational}
 T_{\rm b}=\kappa U+\beta,\qquad
 \kappa\in\Q_{>0},\quad \beta\in\Q.
\end{equation}
Conversely \eqref{hol} and the inverse affine map of
\eqref{dict} give rational constant and slope in $U$.
This proves Theorem~\ref{a}. Equivalently the two points $Z_i$
on $\C/(\Z+U\Z)$ are torsion sections and the bare parameter
is rational affine. Torsion in a family here means that a fixed
integer kills each section throughout the chart, so the integers
in $n Z_i=mU+k$ are locally constant. The order of a single point
is the common denominator of the two corresponding entries
of $a,b$. These are properties of a chosen frame and cusp.
A general integral duality can mix the torus, two-form and gauge
directions. In particular the prescription is not a canonical
pair of holonomies attached to an unmarked K3.

\subsection{The seven curves and the marked point N16}
Set $u=\tau$ on the modular branches of
\cite[Theorem 7.4]{Periods}, ordered as there. Setting
$t_j=\log q_j/(2\pi i)$ with the following lifts fixes the
representative completely.
\[
\begin{array}{l|rrrr}
 &t_1&t_2&t_3&t_v\\\hline
 \mathrm{VIII}\text{-}6&-1/3&-1/6&-1/6&1/3+u/2\\
 \mathrm{VII}\text{-}14a&2u&2u&0&1/2+u\\
 \mathrm{VII}\text{-}14b&1/2+u&1/2+u&0&u/2\\
 \mathrm{VII}\text{-}2a&-1/4&-1/4&0&1/4+u/4\\
 \mathrm{VII}\text{-}2b&-1/6&-1/6&0&1/6+u/6\\
 \mathrm{VII}\text{-}34&u&u&0&2u\\
 \mathrm{IX}\text{-}6&2u/3&-1/3&0&1/3+u/3
\end{array}
\]
Write $[v]=(v,v)$ in the next table only. The last column is
the absolute transcendental determinant for the partner at a
regular non-CM point.
\[
\begin{array}{l|ccccc}
 & U & T_{\rm b} & a & b & |\det T(X)|\\ \hline
 \mathrm{VIII}\text{-}6&u-2/3&u/2-7/12&[-1/2]&(1/6,0)&144\\
 \mathrm{VII}\text{-}14a&4u&7u/2&[-1/4]&[0]&28\\
 \mathrm{VII}\text{-}14b&2u-1/2&7u/4-1/4&[-1/4]&[-3/8]&112\\
 \mathrm{VII}\text{-}2a&u/2-3/4&u/4-1/2&[-1/2]&[1/8]&64\\
 \mathrm{VII}\text{-}2b&u/3-5/6&u/6-1/2&[-1/2]&[1/12]&144\\
 \mathrm{VII}\text{-}34&5u-1&17u/5-3/5&[-2/5]&[-1/10]&136\\
 \mathrm{IX}\text{-}6&2u/3-2/3&u-1/6&[-1/2]&[1/6]&108
\end{array}
\]
The first four columns are substitution into \eqref{inv}.
For the last column write $t=A+Cu$ with rational four-vectors
$A,C$. The rational span of the period at non-CM points consists
of triples $(X,V,W)$ with $V-XA\in\Q C$ and $W$ free, since
$1,u,u^2$ are independent over $\Q$ and $D(C)>0$.
Take $p$ to generate $P\cap\Q C$ and $d$ the smallest positive
$X$ allowing an integral $V$ with $\sum V_i\equiv X\bmod2$.
The three generators of the intersection with $\Lambda_X$ have
outer and middle coordinates $(0,0,-2),(0,p,0),(d,V,d)$.
Their determinant in absolute value is $d^2D(p)$ by expansion.
The resulting $d$ in order are $6,1,2,4,6,2,3$. In particular
the parity of the outer coordinate changes the last type VII
calculation relative to the covering lattice.

At N16 on VIII-6 the input $u=i/\sqrt2$ on this branch is justified in
\cite[\S7]{Integral}. It yields
\[
 \begin{gathered}
 U=-2/3+i/\sqrt2,\qquad
 T_{\rm b}=-7/12+i/(2\sqrt2),\\
 Z=(1/6-u/2,\ 1/3-u/2),\qquad
 a=(-1/2,-1/2),\qquad b=(1/6,0),\\
 G=\begin{pmatrix}1/2&-1/3\\-1/3&17/36\end{pmatrix}.
 \end{gathered}
\]
The two torsion orders are six and two. The real and imaginary
directions of the original period are generated rationally by
\[
 v=(6,(0,-2,-1,-1),-4),\qquad w=(0,(1,0,0,0),0).
\]
Integrality of an element $xv+yw$ in $\Lambda_Y$ is equivalent
to $x,y\in\Z$. The other two lattices both require $y$ even,
while the partner has the halved form. This gives
\[
 \begin{array}{c|ccc}
 &S&Y&X\\ \hline
 T&\langle36,8\rangle&\langle36,2\rangle&\langle18,4\rangle
 \end{array}
\]
and the pullback indices for the degree-four and the degree-two
maps are respectively $2$ and $2$ by the degree formula.
Here the degree-four quotient is the quotient by the even
inversions, while the degree-two map is taken on the alternate
pencil of $Y$. The identical numerical value of the two indices
does not identify their kernels.

\subsection{Four simultaneous choices of gauge directions}\label{split}
The same chart has a representative for each of the other three
pencils, with a different gauge embedding. Here we make the
splittings explicit. For $n=8,16$ put
\[
 D_n=\{x\in\Z^n:\sum x_i\in 2\Z\},\qquad
 D_n^+=D_n+\Z(1/2,\dots,1/2).
\]
Thus $D_8^+=E_8$. Write $\varepsilon_i$ for an ordinary real
coordinate vector and $d_{ij}^{\pm}=\varepsilon_i\pm\varepsilon_j$.
In the lattice $H^2\oplus G_{\rm gauge}(-1)$ identify the
two hyperbolic planes with those of the tube basis. Map
$m_1,m_2$ to the following orthogonal roots $\alpha_1,\alpha_2$
of the positive gauge lattice with the sign reversed.
\[
\begin{array}{l|c|c|c}
 &G_{\rm gauge}&\alpha_1&\alpha_2\\\hline
 \mathrm{standard}& E_8^2&(d_{12}^-,0)&(0,d_{12}^-)\\
 \mathrm{base\text{-}fibre\text{-}dual}& E_8^2&(d_{12}^-,0)&(d_{12}^+,0)\\
 \mathrm{alternate}& D_{16}^+&d_{12}^-&d_{34}^-\\
 \mathrm{maximal}& D_{16}^+&d_{12}^-&d_{12}^+
\end{array}
\]
For each row take the two real cycle holonomies
$a_1\alpha_1+a_2\alpha_2$ and $b_1\alpha_1+b_2\alpha_2$
modulo the gauge lattice. The metric and antisymmetric tensor
are those of \eqref{inv} in this choice of coordinates.

\begin{proof}[Verification of the splitting]
The pair spans a primitive $A_1^2$ in each case. In the rows
using a single block a vector in its span has zero coordinates
outside the support of the pair and therefore cannot be in the
half-integral coset. The even-sum condition for the $d_{12}^\pm$
pair and integrality for the disjoint pair give primitivity.
The first row follows by separate primitivity in each factor.
The first, second and fourth complements are $E_7^2,E_8+D_6$
and $D_{14}$. In the alternate row the integral complement is
$D_{12}+\Z d_{12}^++\Z d_{34}^+$ in orthogonal-sum notation.
Its index-two extension adds the all-halves vector. Thus the
glue is precisely the spin and two half-root classes of
Section~\ref{enhance}. These are the required frame complements,
including torsion data. Since the only ambiguity in the discriminant
map is exchange of the two single classes, it is absorbed by a
block swap for $E_7^2$, a spin exchange for $D_6,D_{14}$, or
exchange of the two $A_1$ blocks for the alternate complement.
The graph argument of Theorem~\ref{projection} extends the
identifications to the whole orthogonal complement of the fibre
and section. This proves the assertion at the level of marked
Narain lattices.
\end{proof}

In particular the orders of the two \emph{cycle} holonomies at
N16 are two and six in every row by primitivity. Their order
of listing differs from the orders six and two of the
\emph{elliptic-coordinate} points $Z_1,Z_2$. Equal scalar
parameters in the chart have different gauge embeddings in
the four rows.

\section{A common short-vector and height rule}\label{enhance}
Let $H_0\subset M$ denote a fixed fibre and section plane and
write $K=H_0^\perp\cap M$. A section together with the fibre
generates $H_0$ using the section plus the fibre as the second
isotropic class. Denote by $R_0$ the root lattice of $K$. We work
with negative-definite lattices and call $-x^2$ the cost of a
negative vector. For a marked period $\Omega\in L_\C$ define
\[
 W=\{v\in L^\vee:(v,\Omega)=0\}.
\]
It is negative definite because the period plane is positive
definite. In particular the bounds below reduce the calculation
to finite enumeration in $W$.

\begin{theorem}\label{projection}
Assume that $R_0$ has full rank in $K$. Identify the discriminant
groups of $K,L$ by the gluing anti-isometry $\sigma:A_L\to A_K$.
Form the set $\mathcal R$ of all $v\in W$ for which some
$k\in K^\vee$ of class $\sigma([v])$ satisfies
$-k^2=2+v^2$. The root vectors of the full frame are precisely
these pairs $(k,v)$. With $\mathcal U=\Q\mathcal R$, its
Mordell--Weil lattice modulo torsion has height form
\[
 \left(\operatorname{pr}_{\mathcal U^\perp}W,\;-(\, ,\, )_L\right).
\]
For the four frames the nonzero $v$ in $\mathcal R$ are exactly
the following short vectors. The symbols in the last three
columns stand for allowed costs in $W$, and a dash excludes that
class. In the columns $m_i$ are the roots of \eqref{narain}.
\[
\begin{array}{l|l|ccc}
 & R_0 & 0 & [m_i/2] & [(m_1+m_2)/2]\\\hline
 {\rm standard}&E_7^2& 2&1/2&-\\
 {\rm alternate}&D_{12}+2A_1&2&1/2&1\\
 {\rm base\text{-}fibre\text{-}dual}&E_8+D_6&2&1/2&1\\
 {\rm maximal}&D_{14}&2&-&1
\end{array}
\]
The ambient-lattice projection statement holds for every primitive
polarization with a specified hyperbolic plane and full-rank
persistent roots, using its own discriminant classes.
\end{theorem}

\begin{proof}
Since $H_0$ is unimodular, the full integral orthogonal complement
of $H_0$ in the K3 lattice is unimodular. The primitive orthogonal
complements $K,L$ in it have the usual graph description
\cite[\S1]{Nik}. Indeed the quotient by $K\oplus L$ injects in
each discriminant group by primitivity, and its order squared
is the product of their orders. It therefore projects bijectively
onto each group. Evenness gives the sign of the discriminant forms.
The Lefschetz theorem on $(1,1)$ classes now gives the algebraic
frame
\[
 \mathcal F=\{(k,v)\in K^\vee\oplus W:[k]=\sigma([v])\}.
\]
All its roots are vertical up to sign and addition of fibre
components by Riemann--Roch and orthogonality to the nef fibre
class. More explicitly an effective vertical combination orthogonal
to the section cannot contain a component met by it. Hence the
lattice $R$ generated by the roots is precisely the sum of the
nonidentity component lattices. Its rational span is
$K_\Q\oplus\mathcal U$ since it contains $R_0$. Orthogonal
projection of $\mathcal F$ off this span, with sign reversed,
gives the Shioda height lattice \cite[\S\S6,8]{SS}. Every
$v\in W$ lifts to $\mathcal F$ by the gluing, proving the formula.
The same computation gives torsion as
$(\mathcal F\cap R_\Q)/R$.

The generic root systems and section groups are those of
\cite[\S2.1]{CHM}. In the standard, dual and maximal cases
$K=R_0$. In these three cases the minima of the two classes
corresponding to $[m_i/2]$ are respectively $3/2,3/2,7/2$,
and the minima of the summed class are $3,1,1$.
Indeed the nonzero class of $E_7^\vee/E_7$ has minimum $3/2$
by the inverse Cartan matrix or $E_8$ gluing. For $D_n$ the
three classes are the vector and the two spin classes of costs
$1,n/4,n/4$, by the even-sum model in $\Z^n$.

For the alternate frame let $v,s,c$ be the vector and spin
classes of $D_{12}$, and $a_1,a_2$ the nonzero classes of the
two copies of $A_1$. The index-two overlattice must adjoin a
spin class plus $a_1+a_2$ because the other isotropic choice,
$v+a_1+a_2$, would introduce a root. Interchange the spin classes
if needed to take $s+a_1+a_2$. In its orthogonal quotient the
three nonzero classes are represented by $v+a_1,v+a_2,a_1+a_2$,
with minima $3/2,3/2,1$. Costs in one class differ by even integers.
The zero class admits cost zero, and all nonzero $v$ must have
positive cost. This proves every column. The symmetry of the
two single classes makes the test independent of their labelling.
\end{proof}

\begin{corollary}\label{heights}
If $W$ has no vector of cost $1/2$, the alternate, dual and
maximal height lattices are isometric. In the absence also of
vectors of cost one, all four height lattices are isometric.
\end{corollary}
\begin{proof}
The projected subspaces $\mathcal U$ are then equal for the
indicated frames. Apply Theorem~\ref{projection}.
\end{proof}

\subsection{A uniform enhancement test}
Put $\mu=\operatorname{Re}U$, $y=\operatorname{Im}U$,
$\nu=\operatorname{Re}T_{\rm b}$, $\kappa=\mathcal A/y$.
In the basis $(f,e,e',f',m_1,m_2)$ take
\[
 v=(j,k,p,q,h_1,h_2),\qquad j,k,p,q\in\Z,\quad 2h\in\Z^2.
\]
Set $A=qa-jb$. The two real equations for $(v,\Omega)=0$ and
the resulting cost are
\begin{align}
 p&=j\nu-(q-j\mu)\kappa-(A-2h)\cdot a,\label{pk}\\
 k&=-q\nu+q\mu\kappa-j|U|^2\kappa+(A-2h)\cdot b,\notag\\
 -v^2/2&=|h-A|^2+\kappa|q-jU|^2.\label{cost}
\end{align}
In fact $Z\cdot Z-TU=-UT_{\rm b}-b\cdot Z$, so the period
equation becomes
$k+pU+(q-jU)T_{\rm b}+(A-2h)\cdot Z=0$. Substitution proves
\eqref{pk} and \eqref{cost}. Thus every new root projection
satisfies
\[
 |j|\le\frac1{\sqrt\kappa\, y},\quad
 |q-j\mu|\le\frac1{\sqrt\kappa},\quad |h-A|\le1 .
\]
In the standard $E_8\times E_8$ frame this is the lattice test for
additional left-moving roots orthogonal to the positive plane.
It includes momentum and winding. Testing only gauge roots in the
two $E_8$ blocks would miss enhancements.

On a rational ray \eqref{rational} the coefficient of $U^2$ in
the period equation is $-j\kappa$. At non-CM points this forces
$j=0$. Elsewhere $j\ne0$ is possible only at roots of explicit
rational quadratics in $U$. These equations are locally finite
on the upper half-plane by \eqref{cost} and \eqref{pk}.
On every compact part of such a ray one can therefore enumerate
all enhancements by a finite search. Bound $j,q,h$ as above, bound
$k,p$ in \eqref{pk} by compactness, and retain the actual period
zeros with the prescribed costs. This applies beyond the seven
modular curves.

\subsection{The rank-two section lattice at N16}
At this point $\mu=-2/3$, $y^2=\kappa=1/2$,
$\nu=-7/12$. Writing $h=(c,d)/2$, \eqref{pk} becomes
\[
 p=-(c+d)/2-j-q,\qquad k=(-c-3j+q)/6.
\]
A basis of $W$ is given in the order $(j,k,p,q,c,d)$ by
the columns of
\[
 V=\begin{pmatrix}
 1&0&0&0\\0&1&-1&0\\1&2&-3&-1\\
 0&1&0&0\\-3&-5&6&0\\-1&-1&0&2
 \end{pmatrix}.
\]
Indeed $c=-3j-5q+6s,\ d=-j-q+2t$ with arbitrary integral $s,t$.
The following finite test checks \emph{all} allowed cost classes.
Loop over $-2\le j\le2$, $|q+2j/3|\le\sqrt2$ and integers
$c,d$ within two of the corresponding entries of $2A$.
Keep integral $p,k$ and test the norm using the indicated Gram
matrix. The output, up to sign, is
\[
 (-1,1,2,1,-2,-2),\quad (-1,1,1,1,-2,0),\quad
 (0,0,1,0,0,-2).
\]
Each has cost two and their span is $A_2(-1)$, as is seen by
taking the first two and their difference. The first two vectors
are $-V_1+V_2-V_4$ and $-V_1+V_2$. This sublattice is primitive
in $W$. By Theorem~\ref{projection} the four frames have the
respective generic roots plus $A_2$, and the torsion equals
$K/R_0$. Project $V_1,V_1+V_3$ off this $A_2$, using
$-v^2= (c^2+d^2)/2-2jk-2pq$. Their images form a basis
of the projected lattice and have Gram matrix
\[
 \begin{pmatrix}3&-1\\-1&7/3\end{pmatrix}.
\]
Its determinant six also follows from $|\det T(X)|=72$ and
the component and torsion determinants. This proves Theorem~\ref{b}.

\subsection{Height forms on every regular non-CM branch}
The same calculation gives the following integral-basis Gram
matrices, writing $\langle s\rangle$ for a rank-one form.
Let $C=\left(\begin{smallmatrix}4&-1\\-1&7\end{smallmatrix}\right)$.
\[
\begin{array}{l|cc}
 &\mathrm{standard}&\text{other three frames}\\\hline
 \mathrm{VIII}\text{-}6&\langle3,6\rangle&\langle3,6\rangle\\
 \text{each type VII}&\langle1,\lambda\rangle&\langle\lambda\rangle\\
 \mathrm{IX}\text{-}6&\langle1\rangle\oplus C&C
\end{array}
\quad
 \lambda=7/2,14,8,18,17
\]
with the five values in the order of the ray table.

Indeed $j=0$. For VIII-6 the equations are
$p=-q-(c+d)/2,\ k=(q-c)/6$ with $h=(c,d)/2$.
A basis of the allowed triples $(q,c,d)$ is
$(1,-5,-1),(0,6,0),(0,0,2)$. In this basis the cost form is
\[
 \begin{pmatrix}9&-12\\-12&18\end{pmatrix}\oplus\langle2\rangle.
\]
The sum of the first two basis vectors and twice the first
plus the second diagonalize the first block to $\langle3,6\rangle$.
Only the last direction projects a root.

On the other six curves write $a=(-s,-s), b=(w,w)$ and let
$n$ be the common denominator of $s,w$. Put
$r=\kappa+2s^2,\ t=\beta+2sw$. The pairs $(r,t)$ are
$(1,0)$ for type VII and $(2,1)$ for IX-6. Now
$p=-rq-s(c+d)$ and $k=-tq-w(c+d)$. Thus $n\mid c+d$ and
this is sufficient. All six denominators are even, in order
$4,8,8,12,10,6$. A basis of triples is
$(0,1,-1),(1,0,0),(0,n/2,n/2)$, with cost form
\[
 \langle1\rangle\oplus
 \begin{pmatrix}2r&sn\\sn&n^2/4\end{pmatrix}.
\]
The first direction, of double discriminant class, projects
a root in the three nonstandard frames only. For type VII
completing the square in the binary block leaves the coefficient
$n^2\kappa/4=\lambda>2$. Its only short direction is therefore
the second basis vector, of zero class and cost two.
For IX-6 subtract the second basis vector from the third to
obtain $C$, of minimum four. This exhausts the tests of
Theorem~\ref{projection} and proves the displayed formulas.

\section{Four explicit Weierstrass charts}\label{frames}
We give an algebraic check with the surface models. It uses no
transcendental determinant or mirror-coordinate value.

\paragraph{Six lines and partner.}
For trinomial factors $(b_i,c_i)$ take the three pairs
$d_i(b_i\pm2\sqrt{c_i})$, $\prod d_i=z$. Write these slopes
$a,b,c,d,e,f$ in that order. With $[ijk]$ the ordered minors of
the line matrix
\[
 \begin{pmatrix}1&1&0&0&-e&-f\\-a&-b&1&1&0&0\\0&0&-c&-d&1&1\end{pmatrix},
\]
compute the six Satake roots by \cite[(2.1),(2.34)]{CMS}
\[
 (\rho_i)_{i=1}^6=
 \begin{pmatrix}
 2&2&-3&-1&-1\\-1&-1&0&-1&2\\-1&2&0&-1&-1\\
 -1&-1&3&2&2\\-1&-1&0&2&-1\\2&-1&0&-1&-1
 \end{pmatrix}
 \begin{pmatrix}[135][246]\\{}[125][346]\\{}[126][345]\\{}[134][256]\\{}[124][356]\end{pmatrix}.
\]
With $s_i=\sum\rho_j^i$ define polynomials
\[
 \begin{split}
 \mathcal S(t)&=\prod(t-\rho_i),\\
 B(t)&=t^3-s_2t/4-s_3/6=t^3-3jt-2k,\\
 A(t)&=(B^2-\mathcal S)/4=lt^2-mt+n .
 \end{split}
\]
The degree bound follows by Newton's identities since $s_1=0$.
The sextic convention fixes all signs, in particular
$m=s_2s_3/48-s_5/20$ as in \cite{VII}. The models are
\[
 Y:\ v^2=u(u^2-2Bu+\mathcal S),\qquad
 X:\ y^2=x(x^2+Bx+A).
\]
Use \cite[Theorem 3.6 and \S4]{CMS} for the identification of the
six-line double plane with the first model on a very general
member. The map
$\psi(u,v)=(v^2/(4u^2),v(u^2-\mathcal S)/(8u^2))$ is verified by
substitution and is generically two-to-one by the quadratic in $u$
obtained from $x=(u-2B+\mathcal S/u)/4$.

\paragraph{Changes of pencil.}
Write $D=m^2-4ln$ and assume $ln\ne0$. Set
$\gamma=(m+\sqrt D)/(2n)$ and $\epsilon=(m-\sqrt D)/2$, so
$A=(1-\gamma t)(n-\epsilon t)$. Starting with the alternate
equation of $X$, use the following triples of functions
$(r,\xi,\eta)$ for the base and two fibre coordinates.
\[
\begin{array}{l|ccc}
 &r&\xi&\eta\\\hline
 \mathrm{standard}&x/(1-\gamma t)&tr^2&r^3y/x\\
 \mathrm{base\text{-}fibre\text{-}dual}&x&tr^2+lr/3&yr^2\\
 \mathrm{maximal}&t+l/x&x&y
\end{array}
\]
Each change has a rational inverse on the indicated open chart.
Substitution gives, respectively,
\begin{align*}
 \eta^2&=\xi^3+r^3F_0\xi+r^5G_0,&
 F_0&=-\gamma r^2-3jr-\epsilon,\quad G_0=r^2-2kr+n,\\
 \eta^2&=\xi^3+r^2F_1\xi+r^3G_1,&
 F_1&=-3jr^2-mr-l^2/3,\\
 \eta^2&=\xi^3+B(r)\xi^2+L\xi+K,&
 L&=-2lr^2-mr+3jl+n ,
\end{align*}
where
\[
 G_1=r^4-2kr^3+(jl+n)r^2+lmr/3+2l^3/27,\qquad K=l(lr+m).
\]
These are charts for the four pencils in
\cite[(2.5),(2.38),(2.41),(2.43)]{CHM}. Here $L,K$ denote
polynomials local to this calculation. In particular the displayed
changes exhibit the four pencils on the \emph{same} surface.

\begin{proposition}\label{fibres}
On the generic members of the seven curves and at N16 let $(h,d)$
be given by
\[
\begin{array}{c|cccc}
 &\text{VIII-6}&\text{five curves of type VII}&\text{IX-6}&\text{N16}\\\hline
 (h,d)&(2,0)&(2,1)&(1,1)&(3,0).
\end{array}
\]
The complete singular fibre lists are as follows. Set
$C_0=2I_2,\ C_1=I_4$.
\[
\begin{array}{l|l|l}
 &\text{distinguished fibres}&\text{remaining fibres}\\\hline
 \mathrm{standard}&2III^*&I_h+(6-h)I_1\\
 \mathrm{alternate}&I_8^*+C_d&I_h+(6-h)I_1\\
 \mathrm{base\text{-}fibre\text{-}dual}&II^*+I_{2+d}^*& I_h+(6-h-d)I_1\\
 \mathrm{maximal}&I_{10+d}^*&I_h+(8-h-d)I_1
\end{array}
\]
The alternate torsion is cyclic of order two. The other torsion
groups are trivial. With $\varrho$ the geometric Picard number,
the respective free ranks are $\varrho-16-(h-1)$ for the standard
frame and $\varrho-16-(h-1)-d$ for each other frame.
All four height determinants equal $|\det T(X)|/(4h)$.
\end{proposition}
\begin{proof}
Divide the Weierstrass discriminants by $16$. For the alternate
pencil the result is $A^2\mathcal S$. For the remaining three
in the order of the last display of equations they are
$r^9P,r^8Q,R$, with
\[
\begin{split}
 P&=-4F_0^3-27rG_0^2,\qquad Q=(-4F_1^3-27G_1^2)/r^2,\\
 R&=B^2L^2-4L^3-4B^3K+18BLK-27K^2 .
\end{split}
\]
Expansion gives $Q(0)=l^2D$ and $[r^8]R=D$, with degrees
$6,6,\le8$ for $P,Q,R$. We check that $d$ records the vanishing
of $D$, $\operatorname{ord}_0 Q=d$, $\deg R=8-d$, and the
multiplicities of the roots of $\mathcal S,P,Q/r^d,R$ are
one entry $h$ and all others simple.

For the five type VII curves the first two pairs are equal
in the chosen scales. Thus $\rho_2-\rho_5=-3(e-f)(ad-bc)=0$.
For VIII-6 the second and third pairs are proportional and
$\rho_2-\rho_3=3(a-b)(cf-de)=0$. In type VII and IX the last
slope $f=0$. Direct substitution gives
\[
 A(t)=\tfrac{81}{16}(a-b)^2(c-d)^2 e^2
 (t-e(a+b)(c+d)+1+3abcde^2)^2 .
\]
At N16 take the three factors $(2,49),(24,294),(24,294)$ with
$z=-1/60000$ and $(d_1,d_2,d_3)=(1,1,z)$. After dividing
all six roots by $98/625$ they are
$-8,-8,-8,-5\pm6\sqrt6,34$. Hence
\[
 (j,k,l,m,n)=(305/2,5173/2,670761/16,-3758319/4,23435001/4).
\]

For clarity we specify the exact open-condition checks in
\texttt{frames.py}. For each parametrization of \cite{SL}
in the coordinates of \cite{VII}, the script lists all six
slopes as functions of the rational curve parameter and substitutes
$1/10$. It also checks the N16 values above. In every case
$ln\ne0$, and the pairs
\[
 (A,B),\qquad(F_0,G_0),\qquad(F_1,G_1),\qquad(B^2-3L,R)
\]
have nonzero resultants. At the witnesses $D=0$ exactly for
$d=1$. The square-free multiplicity lists, written with the
number of simple entries as a superscript, are
\[
\begin{array}{c|ccc}
 &\mathcal S,P& Q &R\\\hline
 \mathrm{VIII}\text{-}6&(2,1^4)&(2,1^4)&(2,1^6)\\
 \text{type VII}&(2,1^4)&(2,1^4)&(2,1^5)\\
 \mathrm{IX}\text{-}6&1^6&1^6&1^7\\
 \mathrm{N16}&(3,1^3)&(3,1^3)&(3,1^5)
\end{array}
\]
Here $Q$ includes its simple zero at the origin for $d=1$.
Thus the degree, exact origin orders and resultant conditions
hold generically, and the forced multiplicity of $\mathcal S$
is exact. For the other charts a multiple Satake root of order
$h$ with $B\ne0$ gives a total-space singularity $A_{h-1}$ at
$x=-B/2,\ y=0$ in the alternate equation, by completing the
square in $x^2+Bx+A$. Since $xA\ne0$ there, all three changes are
locally invertible at that point and its base coordinate avoids
the distinguished additive fibres. The resultant tests imply
all remaining singular fibres are multiplicative. Thus the
singularity forces an $I_h$ there in each chart. The witnesses
bound further multiplicities by openness of the simple-root
condition after dividing out this forced factor.

The valuations now give the displayed lists by the Kodaira
table \cite[\S4]{SS}. In detail the standard short coefficients
have orders $3,5$ at both ends. For the dual chart they have
orders at least four and exactly five at infinity, and the
orders of $c_4,\Delta$ are $2,8+d$ at zero. At infinity the
alternate and maximal charts have $c_4$ of order two and
discriminant orders $14$ and $16+d$ respectively. This uses
the degree-two fundamental bundle, so the total discriminant
degree is $24$. The star fibres and multiplicative fibres give
only rational double points on the minimal Weierstrass models.
The same applies to $Y$, with discriminant divided by $16$
equal to $16A\mathcal S^2$. The double plane has ordinary nodes
and at most a triple crossing giving $D_4$ on these loci.
This follows directly from the line matrix, excluding transversal
products one. These conditions hold at the same witnesses.
Simultaneous resolution over a disk after finite base change
\cite[Theorem 26]{Greer} thus applies as in Section~\ref{cal}.

For torsion we use \cite[\S\S7,8]{SS}. In the standard pencil
the total possible local correction is at most
$2(3/2)+2/3<4$, excluding nonzero torsion by the height formula.
The dual pencil has a $II^*$ fibre. At an additive fibre torsion
injects into the component group in characteristic zero, so
dual torsion is trivial. For the maximal pencil it must be
two-primary. Any rational root of its monic cubic belongs to
$\C[r]$ and divides $K$, hence is constant or linear. Neither
is possible by the highest term in $B\xi^2$. The alternate
pencil has an $I_8^*$ component group of exponent two and exactly
one nonzero rational two-torsion point since $\mathcal S$ is
not a square. The Shioda--Tate formula now gives the ranks.
The product of the root determinants divided by the squared
torsion order equals $4h$ in each case. The discriminant formula
for elliptic surfaces proves the height assertion.
\end{proof}

\section{Descent to a modular curve and the obstruction to a global cusp}\label{global}
The local dictionary leaves a global question even at the level of periods. Under a modular substitution on the source curve the integral charge lattice on the target must glue. In contrast, a single choice of momentum and winding directions would also require a fixed isotropic plane. We give the two tests separately.

Fix one of the four frames and take the orthogonal complement $\Lambda$ of its fibre and section plane in the K3 lattice. This is the integral lattice of signature $(2,18)$ in this marking. The lattice $L$ is primitive in $\Lambda$. Use $U$ itself as the coordinate on the upper half-plane, and fix rational $a,b,\beta,\kappa$ as in \eqref{hol} and \eqref{rational} with $\kappa>0$. The period in \eqref{narain} has the form
\[
 \Omega(U)=v_0+Uv_1+U^2v_2,\qquad
 v_2=-\kappa e,\qquad v_i\in L_{\Q}.
\]
In fact $Z^2-TU=b\cdot b-(a\cdot b+\beta)U-\kappa U^2$. The coefficient of $f$ is one and the coefficient of $f'$ is $U$. The three vectors are therefore independent.

\begin{theorem}\label{descendray}
For a sufficiently divisible positive integer $m\ge3$ there is an integral representation of the principal congruence subgroup $\Gamma(m)$ on $\Lambda$, fixing the orthogonal complement of $P=\langle v_0,v_1,v_2\rangle_{\Q}$ pointwise. Its equivariant period map descends to the modular curve of level $m$, with the two torsion sections on the source elliptic family. The representation at infinity is unipotent with logarithm of nilpotency index three. No subgroup of finite index preserves a nonzero totally isotropic rational subspace of $\Lambda_\Q$.
\end{theorem}
\begin{proof}
Direct polarization gives
\[
 (\Omega(U),\Omega(V))=-\kappa(U-V)^2.
\]
Indeed the constant and quartic terms vanish since $v_0,v_2$ are isotropic, the mixed outer product is $-\kappa$, and $v_1^2=2\kappa$. Thus $P$ has signature $(2,1)$ and $P^\perp$ is negative definite in $\Lambda_\Q$. For $\gamma$ with rows $(A,B),(C,D)$ and determinant one define
\[
 R(\gamma)\Omega(U)=(CU+D)^2\Omega((AU+B)/(CU+D)).
\]
Expanding the right side determines the images of all three coefficients. Composing substitutions proves the representation law. The identity for the pairing proves isometry after cancellation of the two denominators. Extend by the identity on $P^\perp$. In an integral basis of $\Lambda$ the entries of $R(\gamma)-1$ are rational polynomials of degree at most two in $A-1,B,C,D-1$ with zero constant term. Take $m$ divisible by every coefficient denominator. This makes both $R(\gamma)$ and $R(\gamma^{-1})$ integral for $\gamma\in\Gamma(m)$. It also respects all glue vectors since the basis was taken in the full lattice. The same choice can be enlarged for the other three frames and the denominators of $a,b$.

The period lines now define a section of the associated period bundle. The torsion section $Ua_i-b_i$ of the elliptic curve transforms with factor $(CU+D)^{-1}$ modulo periods. Indeed multiplying the new coordinate by $CU+D$ and subtracting the old one gives
$((A-1)a_i-Cb_i)U+Ba_i-(D-1)b_i$, which is integral in $U,1$. At infinity the matrix of translation by $m$ sends $v_0$ to $v_0+mv_1+m^2v_2$, $v_1$ to $v_1+2mv_2$ and fixes $v_2$. The square of its difference from the identity sends $v_0$ to $2m^2v_2$ and the cube vanishes, giving the assertion about the logarithm.

Any finite-index subgroup contains powers of both opposite elementary unipotents. A subspace invariant under those powers is invariant under the corresponding one-parameter groups because the entries depend polynomially on the parameter. On $P$ these groups give the irreducible symmetric square. Explicitly, their logarithms move between successive vectors of the ordered basis in opposite directions with nonzero coefficients. Repeatedly applying the first to a nonzero vector produces a multiple of $v_2$, and the other then generates the full basis. A totally isotropic subspace has dimension at most two. Its projection to $P$ would be invariant and hence zero. It must lie in the negative definite complement and consequently vanishes.
\end{proof}

\paragraph{What descends.}
This constructs an integral local system on a finite level of the modular parameter and a period section. The level can be read off by clearing the indicated matrices without a guess about the discriminant action. If the actual geometric family is available only on an open curve, restrict the construction there. The obstruction concerns the representation just constructed over the full modular curve. It does not exclude a geometric description on a simply connected chart or assert uniqueness of the representation of a smaller monodromy group. In particular a finite level that keeps all torsion labels need not keep a single geometric cusp. Establishing a compactification with specified degeneration data and a spectrum requires independent physical input.
\paragraph{Sufficient levels for the seven curves.}
Use the basis in \eqref{narain}, with Gram matrix $J$. If $B$ has columns $v_0,v_1,v_2$, let $D_0=B^tJB$. The change on $L^\vee$ is integral with values in $L$ when the following matrix has integral entries:
\[
 B\left[
 \begin{pmatrix}
 D^2&2CD&C^2\\ B'D&AD+B'C&AC\\ (B')^2&2AB'&A^2
 \end{pmatrix}-I_3\right]D_0^{-1}B^t .
\]
Here, to distinguish the frame matrix from the upper right entry of $\gamma$, write $\gamma=\left(\begin{smallmatrix}A&B'\\ C&D\end{smallmatrix}\right)$. In the middle row the first and second entries are $B'D$ and $AD+B'C$. Indeed the orthogonal projection to basis coordinates is $D_0^{-1}B^tJ$, while $L^\vee$ in these coordinates is $J^{-1}\Z^6$. For every vector of the glued lattice its projection to $L$ lies in $L^\vee$, proving sufficiency for all four frames. Expanding at the identity and clearing coefficient denominators as in \texttt{descent.py} gives the following sufficient levels in the variable $U$ in table order:
\[
 648,\quad56,\quad896,\quad512,\quad2592,\quad1700,\quad972 .
\]
Each kills the indicated torsion coordinates. We now sharpen the bound.

\subsection{Exact principal levels with the complement fixed}
One can replace the sufficient bound by an exact test. This matters for the global model since a level specifies the loops under which one is claiming an integral action. Let $K(\gamma)$ denote the displayed six-by-six matrix above, let $d$ clear its coefficients expanded at the identity, and use the same basis. The ambient lattice is unimodular.

\begin{theorem}\label{minimallevels}
For the representation of Theorem~\ref{descendray} the maximal subgroup of $\mathrm{SL}_2(\Z)$ acting integrally is exactly
$\{\gamma:K(\gamma)\in M_6(\Z)\}$. With the two ordered Wilson coordinates fixed, impose in addition
$(A-1)a-Cb,\ B'a-(D-1)b\in\Z^2$.
The least principal levels for this integral action in $U$, with or without those two labels, are as follows.
\[
\begin{array}{lrrrrrrr}
 &\mathrm{VIII}\!-\!6&\mathrm{VII}\!-\!14a&\mathrm{VII}\!-\!14b&
 \mathrm{VII}\!-\!2a&\mathrm{VII}\!-\!2b&\mathrm{VII}\!-\!34&\mathrm{IX}\!-\!6\\\hline
 d&648&56&896&512&2592&1700&972\\
 \mathrm{ord}(a,b)&6&4&8&8&12&10&6\\
 m_{\min}&36&28&112&32&72&170&54
\end{array}
\]
\end{theorem}
\begin{proof}
Primitivity gives a surjection from the dual of the ambient lattice to $L^\vee$ since a basis of $L$ extends to an integral basis. Unimodularity realizes every such functional by a vector in the ambient lattice. The difference of that vector and its transform is in $L_\Q$, hence must lie in $L$ if integral. This proves necessity of the matrix test. Sufficiency was proved above, and the determinant is one. For the two labels the transformation formula gives precisely the two additional integral vectors. The two elementary shears of step $m$ show that a principal level must clear both denominators.

For a candidate $m$ it is enough to test
\[
 U_m(r,s)=I+m\begin{pmatrix}-rs&r^2\\-s^2&rs\end{pmatrix},
 \qquad 0\le r,s\le4.
\]
Indeed the entries of $K(U_m)$ are polynomials of degree at most four in each variable. On the indicated grid all their successive forward differences at zero are integral if the values are. The expansion in $\binom r i\binom s j$ proves integrality everywhere, including negative integers.

Here is why these tests suffice for the whole group. Reduce modulo $d$, since the test depends only on that reduction. Powers of $U_m(1,0)$ and $U_m(0,1)$ give all upper and lower shears of parameter in the ideal $(m)$. All conjugates are available, since conjugating the upper shear gives the displayed matrix with first column $(r,s)^t$ of the conjugator. Work separately over each $\Z/p^a$ by choosing the shear parameter zero on the other factors by the Chinese remainder theorem. When $m$ is a unit, elementary shears generate the group by row reduction. Otherwise a matrix congruent to the identity modulo $(m)$ has invertible first entry, and shears in $(m)$ eliminate its off-diagonal entries. It remains to obtain $\operatorname{diag}(u,u^{-1})$ for $u\equiv1$ modulo $(m)$. Write $w(u)=E_{12}(u)E_{21}(-1/u)E_{12}(u)$ with $E$ denoting elementary shears. Then $w(u)w(1)^{-1}$ is this diagonal and is trivial modulo the normal subgroup generated by the indicated shears, since each of the three parameters agrees modulo $(m)$ with the parameter at $1$. This proves sufficiency. Necessity follows since every test matrix belongs to $\Gamma(m)$.

For reproducibility, substitute $(A-1,B',C,D-1)=m(-rs,r^2,-s^2,rs)$ into $dK$ and collect each entry as $m h_1+m^2 h_2$. Retain $1\le m\le d$ precisely when all these integers vanish modulo $d$ on the grid. The script \texttt{least.py} verifies that the accepted residues are exactly the multiples of the last row. Each such level clears the middle row.
\end{proof}
These are integral period and charge data in a specified representation. If the complement may move or if an unmarked moduli problem identifies different labels the level problem changes. This calculation does not determine the degenerations or spectrum of a compact physical model.

\section{Boundary values of the periods and of both sections}
The integral gluing in Theorem~\ref{minimallevels} gives more
information than a list of allowed loops. The same marking
computes the two torsion labels at every cusp. The degeneration
statement below is for a variation of Hodge structure. A chosen
model of a compactification need not extend smoothly there.

\begin{theorem}\label{endray}
Let $m\ge3$ realize the integral action and the two labels as in
Theorem~\ref{descendray}, with $ma,mb$ integral. On the compact
modular curve $X(m)$ the extended period line is the square of
the extended elliptic Hodge bundle. Write
\[
 \mu=\frac{m^3}2\prod_{p\mid m}(1-p^{-2}).
\]
The degree of this line is $\mu/6$. At every one of the
$\mu/m$ cusps the logarithm $N$ of monodromy has rank two
and $N^2$ has rank one. On the rank-twenty system the limit is
Hodge--Tate with graded dimensions $1,18,1$ in weights $0,2,4$.

Choose a scaling matrix $\gamma=\left(\begin{smallmatrix}A&B\\
C&D\end{smallmatrix}\right)$ at a cusp. In this chart the two
sections have component and multiplicative coordinates
\[
        m(Aa-Cb)\bmod m,\qquad
        \exp(2\pi i(Ba-Db))
\]
coordinatewise on the smooth locus of the limiting $m$-gon.
For the least levels, the last column counts cusps where
\emph{both} components are zero, allowing nontrivial units.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Line&$m$&Cusps&Degree&Both zero\\\midrule
VIII-6&36&432&2592&0\\
VII-14a&28&288&1344&48\\
VII-14b&112&4608&86016&384\\
VII-2a&32&384&2048&32\\
VII-2b&72&1728&20736&72\\
VII-34&170&10368&293760&576\\
IX-6&54&972&8748&81\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
The moving rational representation is the symmetric square of
the elliptic representation, as follows by expanding the
transformation law for $\Omega$. This identifies filtrations
as well, since the highest line determines its orthogonal plane.
The complement is a constant space of type $(1,1)$.
The elliptic frame on $\mathbb C/(\mathbb Z+U\mathbb Z)$
is $dz$. Pullback under the modular isomorphism introduces one
factor $(CU+D)^{-1}$. The frame for the highest line therefore
has the transition of $(dz)^2$. At infinity, with
$q_m=\exp(2\pi i U/m)$, take the logarithm of the translation
matrix. It takes $v_0$ to $mv_1$, $v_1$ to $2mv_2$, and $v_2$
to zero. In the single-valued frame of the canonical extension,
$\exp(-UN/m)\Omega(U)=v_0$. There is neither a pole nor a zero.
The elliptic analogue gives the same calculation in degree one.
Conjugation by $R(\gamma)$ gives this description at every
cusp, since $\Gamma(m)$ is normal. Rational conjugacy is enough
for the nilpotent ranks and the filtration. The weight flag on
the moving block consists of $v_2$, then $v_2,v_1$, then all
three vectors. Its three one-dimensional rational graded pieces
are Tate, and the constant complement supplies seventeen
additional middle classes. This proves the limit assertion
with the usual monodromy filtration centered at two.

Primitive columns $(A,C)$ modulo $m$ up to sign label the cusps.
Indeed a primitive column completes to a matrix of determinant
one over $\mathbb Z/m$, any two completions differ by a translation,
and elementary operations over the local factors give surjectivity
of reduction from $\mathrm{SL}_2(\mathbb Z)$. The number of
columns is $m^2\prod_{p\mid m}(1-p^{-2})$ before sign, by
inclusion-exclusion. Sign acts freely. There are $m$ completions
of each column, so every width is $m$ and the effective index
is $\mu$. The weight-twelve discriminant
$q\prod_{j>0}(1-q^j)^{24}$ has no interior zero and vanishes to
order $m$ at every cusp. Its divisor computes twelve times the
degree of the elliptic line, giving the stated result.

Write the base parameter as $\gamma U$. Multiplying the elliptic
coordinate by $CU+D$ gives $(Aa-Cb)U+Ba-Db$. In multiplicative
uniformization modulo $q_m^{m\mathbb Z}$ this is the quoted unit
times $q_m^{m(Aa-Cb)}$. For the split multiplicative polygon
the valuation modulo $m$ selects the component and removing the
valuation gives its unit. This can also be seen by gluing annuli
with coordinates $z/q_m^j$ and $q_m^{j+1}/z$ at a node, whose
product is $q_m$, with indices cyclic modulo $m$. This is the
Tate curve description of multiplicative reduction, compare
\cite{SS} and \cite{KM}. Negating the column negates the component
and inverts the unit, and translating the chart changes the choice
of parameter by a root of unity. Neither affects simultaneous
membership in the identity components.

To reproduce the last column, for $0\le A,C<m$ retain
$\gcd(A,C,m)=1$ and count the solutions to
$A(ma_i)=C(mb_i)\bmod m$ for both $i$, then divide by two.
The seven finite loops are in \texttt{cusps8.py}. For example
on VIII-6 the second equation requires $A$ even, and the first
then requires $6\mid C$, contradicting primitivity. In particular
the exceptional zero in the table is independent of any
rounding in an analytic period computation.
\end{proof}

\paragraph{An algebraic model of the moving rational variation.}
Take the fibre square of the universal elliptic curve on the
open modular curve, blow up its inversion fixed locus and take
the quotient by inversion. This gives the relative Kummer
surface. The two actions of $[-1]$ and the exchange of factors
are algebraic. K\"unneth and the odd projectors cut out
$H^1\otimes H^1$, and the negative exchange projector cuts
out its ordinary symmetric square by the sign in degree one.
This summand survives the quotient by simultaneous inversion
by push-pull over $\mathbb Q$. Blowing up adds only Tate
classes. Thus the whole moving rational variation above has a
geometric realization, with the comparison given by the
coefficient vectors of $\Omega$. The polarization may be
rescaled by a rational factor. This construction does not
identify the integral gluing of this model with every marked
frame, nor does a torsion component determine a physical
spectrum.

\section{Physical scope and checks}
\paragraph{Which data are now specified?}
In the usual eight-dimensional heterotic interpretation the
positive plane of the standard frame gives the torus metric,
antisymmetric tensor and the two holonomies of
Section~\ref{tube}, modulo lattice dualities. Equations
\eqref{pk}--\eqref{cost} test the extra norm-two states of its
orthogonal lattice in the convention of positive gauge norms.
For instance the extra $A_2$ at N16 includes vectors with
$j\ne0$. At a generic point of VIII-6 only the pair
$\pm(0,0,1,0,0,-2)$ persists among its six projected roots.
The enhancement there is $A_1$. The test recovers information
lost by keeping only the unbroken roots of each gauge block.

In the interpretation of \cite[\S4]{CHM}, the standard and
base-fibre-dual pencils belong to the $E_8\times E_8$ descriptions
and the alternate and maximal pencils to the
$\operatorname{Spin}(32)/\Z_2$ descriptions. The different
choices of section and fibre change the orthogonal complement.
The four rows of Proposition~\ref{fibres} determine the
corresponding geometric semisimple root data on the F-theory
side. In particular four equal height lattices at N16 coexist
with four distinct semisimple root systems. A base isogeny or
a Narain duality identifying the four physical vacua does not
follow from the birational maps of total spaces.

Section~\ref{split} fixes one splitting for each of the four frames.
None of those choices is intrinsic to the unmarked surface. Global families require
transition functions and monodromy data. No dilaton value,
global gauge group, spectrum or five-brane configuration
is inferred here. The height rank counts geometric sections.
The classification of elliptic pencils on the specialized
surface and the construction of lower-dimensional backgrounds
are separate problems.

\section*{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/XI/}. The principal entry points are \path{Code/XI/cusps8.py}, \path{Code/XI/descent.py}, \path{Code/XI/frames.py}, \path{Code/XI/least.py}, \path{Code/XI/wilson.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The two scripts \texttt{wilson.py} and \texttt{frames.py} use
exact arithmetic in Python with SymPy. The former checks the
change of basis, computes the entries of the ray tables, and
enumerates the projected roots and height matrix at N16.
The latter checks the polynomial chart identities and the
specializations in Proposition~\ref{fibres}.
The regular-branch mirror map, integral covering-lattice
calibration and the CM lift in \cite{Periods,Integral} remain
mathematical inputs to the marked results. The scripts do not
certify those inputs. The lattice rule and Weierstrass tests
can be read independently.

The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{Seven Lines grid in the Supercongruences Atlas} records numerical values on the original real branches. The point N16 on the second component lies outside that grid. The local checks are separate from the numerical catalogue.

\paragraph{Preparation.}
This research manuscript, including the symbolic checks, was prepared with OpenAI assistance for further review by both authors.

\end{document}